\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[letterpaper,textwidth=5.68in,textheight=8.58in,centering,headsep=15pt]{geometry}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{positioning,fit,backgrounds,calc}
\usepackage{enumitem}
\usepackage[bookmarksnumbered,colorlinks]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{productdisplay.1}{220F}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{producttext.1}{220F}
  \pdfglyphtounicode{coproductdisplay}{2210}
  \pdfglyphtounicode{coproductdisplay.1}{2210}
  \pdfglyphtounicode{coproducttext}{2210}
  \pdfglyphtounicode{coproducttext.1}{2210}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{uniondisplay.1}{22C3}
  \pdfglyphtounicode{uniontext}{22C3}
  \pdfglyphtounicode{uniontext.1}{22C3}
  \pdfglyphtounicode{unionsqdisplay}{2A06}
  \pdfglyphtounicode{unionsqdisplay.1}{2A06}
  \pdfglyphtounicode{unionsqtext}{2A06}
  \pdfglyphtounicode{unionsqtext.1}{2A06}
  \pdfglyphtounicode{simequal}{2245}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{slashbig}{002F}
  \pdfglyphtounicode{backslashbig}{005C}
\fi
\definecolor{ink}{HTML}{183C56}
\definecolor{water}{HTML}{09665D}
\hypersetup{linkcolor=ink,citecolor=water,urlcolor=water,
 pdftitle={Spaces of long links and knot exteriors},pdfauthor={},
 pdfsubject={Topology of spaces of embeddings in dimension three}}
\setlist[enumerate]{leftmargin=2.25em,label=\textup{(\roman*)},itemsep=3pt,topsep=4pt}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\numberwithin{equation}{section}
\newcommand{\E}{\mathcal E}
\newcommand{\K}{\mathcal K}
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\T}{\mathcal T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\rel}{\mathbin{\mathrm{rel}}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\mc}{\mathcal H}
\newcommand{\cut}{\mathbin{\backslash\!\backslash}}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\Conf}{Conf}
\DeclareMathOperator{\Map}{Map}

\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\im}{im}
\newcommand{\weak}{\xrightarrow{\ \simeq_w\ }}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\allowdisplaybreaks[1]
\begin{document}
\title[Spaces of long links and knot exteriors]{Spaces of long links and knot exteriors}

\begin{abstract}
Every path component of the space of parametrized long links in three-space
has the homotopy type of a finite product of long-knot components.
We locate the factors inside the link exterior. More generally, for a compact
connected three-dimensional submanifold of the three-sphere with connected
nonempty boundary, extension by the identity from disjoint knot exteriors
induces a weak equivalence of boundary-relative diffeomorphism groups.
At each characteristic annulus, the fixed boundary on one adjacent
piece forces the relative twist number to vanish.
Conversely, starting with any long link of at least two strands, one can
realize every such product by changing just one prescribed strand through
a ribbon concordance. There are infinitely many realizations with pairwise
nonhomeomorphic exteriors. For these links, forgetting the modified strand is
nullhomotopic, and the inclusion of each fiber component is a homotopy
equivalence.
\end{abstract}
\maketitle
\markboth{Spaces of long links and knot exteriors}{Spaces of long links and knot exteriors}

\section{Introduction}\label{sec:intro}

A motion of a long link can involve all its strands, even when each strand,
considered separately, is unknotted. Which spaces are needed to describe
such motions up to homotopy? For a single strand, Hatcher and Budney
reduce the answer to standard spaces and actions read from the satellite
structure of a knot. For several strands the exterior has a single boundary
surface of higher genus. It can have compressing disks, and even after
compression its characteristic decomposition can contain annuli as well
as tori. It is therefore natural to expect new types of factors.

Write $\E_L$ for the component of a smooth long link $L$ with $m\geq 1$
labelled, parametrized strands. The strands agree with prescribed affine
lines outside a fixed box. We use the smooth topology. In the ball model
the intervals are proper and their values and all derivatives at their
ends are prescribed, as in \cite[Definition~1.1]{BK}. Write $\K_J$ for the
one-strand component obtained by opening a knot $J\subset S^3$ along a
short trivial arc. All products below are finite, and the empty product
is a point.

\begin{mainthm}[Long-link components]\label{thm:links}
For each $L$ there are nontrivial knots $J_1,\ldots,J_s$ such that
\begin{equation}\label{eq:product}
                  \E_L \simeq \prod_{j=1}^{s}\K_{J_j}.
\end{equation}
The factors can be read from the compact exterior of $L$ by the procedure
in Section~\ref{sec:procedure}. They occur with multiplicity, with no
quotient by permutations of equal factors.
\end{mainthm}

Together with Budney's recursion \cite{Budney}, this answers
Koytcheff's Problem~1.89(a) in the K3 list \cite{K3}. In particular, the
one-strand spaces suffice even for prime noncentral two-string links, the
first question at the end of \cite{BK}. The knots in \eqref{eq:product}
need not be the closures of individual strands. They are specified by
\emph{regions of the exterior}. The number of such regions is unbounded
already for two strands.

\subsection{Where the factors live}
For a compact manifold $V$ let $\D(V)$ denote the group of smooth
diffeomorphisms whose infinite jet on $\partial V$ is that of the identity.
This boundary convention makes extension by the identity a smooth
operation. It gives the same weak homotopy type as pointwise fixation of
the boundary. Put $E(J)=S^3\setminus\Int\nu J$, where $\nu$ denotes a
closed tubular neighborhood.

\begin{mainthm}[Support in knot exteriors]\label{thm:support}
Let $X\subset S^3$ be a compact connected smooth three-dimensional
submanifold with connected nonempty boundary. There are pairwise disjoint
compact submanifolds $Q_j\subset\Int X$, each diffeomorphic to the exterior
of a nontrivial knot $J_j$, for which simultaneous extension by the identity
is a weak homotopy equivalence of topological groups
\begin{equation}\label{eq:support}
              \prod_{j=1}^{s}\D(Q_j) \weak \D(X).
\end{equation}
\end{mainthm}

Thus every relative mapping class has a representative supported on
the indicated regions. A relation between such representatives holds
precisely when it holds on each region separately. In particular no
twists on the interfaces have to be divided out of the groups on the
left of \eqref{eq:support}.

\subsection{Realization with fixed strands}
For a chosen strand $i$ let $p_i$ forget that strand. Given an initial
link $C$, put $U=C_{\widehat i}$, the union of its other strands. By
a ribbon concordance from $C$ to $L$ we mean a smooth concordance in
$B^3\times[0,1]$ with $C$ at height zero, $L$ at height one, vertical
ends and no interior local maxima of the height function.

\begin{mainthm}[One moving strand]\label{thm:realization}
Fix $m\geq2$, an $m$-strand long link $C$, an index $i$, and a product
$P=\K_{J_1}\times\cdots\times\K_{J_s}$. There are infinitely many $L$
with pairwise nonhomeomorphic compact exteriors such that
\begin{enumerate}
\item $L_{\widehat i}=U$ pointwise. The strand $L_i$ is homotopic to
$C_i$ relative to its ends in the complement of $U$. There is a ribbon
concordance from $C$ to $L$ equal to the product on $U$.
\item $\E_L\simeq P$. The map $p_i\colon\E_L\to\E_U$ is nullhomotopic.
\item For the strict fiber $F=p_i^{-1}(U)$ in $\E_L$, the inclusion of
each path component of $F$ into $\E_L$ is a homotopy equivalence.
The group $\pi_1(\E_U,U)$ acts freely and transitively on $\pi_0 F$.
\end{enumerate}
\end{mainthm}

In particular, every link-homotopy class and every smooth concordance
class at fixed strand number $m\geq2$ exhibits the full range of
component types. More is true in the construction. A single family
representing the homotopy type of $\E_L$ can be obtained by motions
inside disjoint balls missing $U$ (Proposition~\ref{prop:local}).
This explains the assertion about the strict fiber, in which the other
strands are fixed throughout a motion.

\subsection{Relation to previous work}
Burke and Koytcheff identify the component of a string link with a
classifying space of diffeomorphisms of its exterior and prove the
product formula for split string links \cite[Lemma~6.7 and
Proposition~6.11]{BK}. Their stacking theorem
\cite[Theorem~6.8]{BK} and the colored operad of Batelier and
Ducoulombier \cite[Theorem~4.11]{BD} describe how two-string-link
components are assembled. In the latter description three long-knot
inputs account for local knots on either strand and cabling both strands
together. The components of prime noncentral two-string links remain
as generating spaces. Theorem~\ref{thm:links} determines their underlying
homotopy types. Taking the noncentral input to be trivial in the proof
of \cite[Theorem~4.11]{BD} already realizes any three long-knot factors
on two strands. Replacing one input by a connected sum need not give
a product of the summand spaces (Example~\ref{ex:copies}).
Theorem~\ref{thm:realization} realizes arbitrarily many independent
factors even on two strands with one fixed. We do not address
compatibility with all operadic compositions.

For closed links, Havens and Koytcheff \cite[Theorem~1.1(A)]{HK}
give a recursion for irreducible framed links modulo rotations of $S^3$.
The boundary marking for long links is different. The endpoints and
the tubes around the strands together give one fixed surface. In the
atoroidal case with $m\geq2$, the vanishing of the relative mapping
class group already follows from Cho and Koda's work on handlebody-knots
\cite[Lemma~2.3]{CK}. Our concern is the contribution of the toroidal
regions and the possibility of relations between them.

The main input for Theorem~\ref{thm:support} is the analysis of relative
diffeomorphism groups by Hatcher and McCullough \cite{HM}. Their general
result gives a finite aspherical classifying space and a filtration of
the mapping class group. To obtain the direct product here we use the
boundary marking twice. First, on one side of each characteristic annulus
the marking forces its relative twist number to vanish. Second, the piece
meeting a boundary of genus at least two has a trivial relative mapping
class group even when its frontier tori are free to move. Its relative
diffeomorphism group also has trivial fundamental group. These two
vanishings have different roles in the proof.

Sections~\ref{sec:model}--\ref{sec:procedure} prove the product formula.
Section~\ref{sec:real} combines the support calculation with Myers'
excellent arc theorem \cite{Myers} to prove Theorem~\ref{thm:realization}.
Section~\ref{sec:read} describes the groups and gives examples.

\section{The boundary marking}\label{sec:model}

\subsection{Relative groups and collars}
Write
\[
 \mc(V,C\rel R)=\pi_0\Diff(V,C\rel R)
\]
for isotopy classes of diffeomorphisms preserving $C$ setwise and fixing
$R$ pointwise, with these conditions imposed throughout an isotopy.
We omit $C$ when there is no setwise marking. We write $V\cut C$ for the
result of cutting along a properly embedded two-sided surface. We use
product neighborhoods at cuts and round corners when taking exteriors.

We recall two conventions concerning smooth gluing. The inclusion
$\D(V)\to\Diff(V\rel\partial V)$ is a weak equivalence, as used in
\cite[proof of Proposition~4.7]{BD}. One may also use maps equal to
the identity in a collar of the boundary. When a two-sided cutting
surface is fixed pointwise and its sides are preserved, cutting gives
independent relative mapping classes on the two faces. In the reverse
direction we use representatives equal to the identity on collars,
or equivalently glue maps with identity jets.

Here is the collar argument at the level of mapping classes. A map fixing
a face carries its product collar to another collar with the same zero
section. The uniqueness of collars, applied on both sides to the germ
of a bicollar, straightens the map to the identity on a smaller product
neighborhood. Equivalently, rescaling the normal coordinate first
linearizes the germ in the normal direction, and the remaining positive
normal multiplier contracts to $1$. Isotopy extension realizes this
deformation on a neighborhood of the face. At the boundary of a proper
face one first straightens the outer boundary in product coordinates
adapted to the face. All these choices can be made for a path, relative
to endpoints already straightened, by the parametric collar theorem.
Thus gluing is injective as well as surjective on the mapping classes
with the faces fixed. The argument works with further disjoint interior
markings. We use the restriction fibrations of isotopy extension
\cite{Palais}, including the relative versions for manifolds with
boundary \cite[Corollaries~3.7 and~3.8]{KM}.

We spell out the end convention. On cutting a smooth long link at the
faces of the box, the interior jets agree to all orders with those of
the prescribed exterior arcs. This is precisely what is needed to glue
the arcs back smoothly. For the usual cylinder $[-1,1]\times D^2$ with
standard strands $t\mapsto(t,x_k)$ one can also leave a fixed outer
collar stationary. For $0<a\leq1$, replace each strand $e_k$ on
$[-a,a]$ by $T_a e_k(t/a)$, where $T_a(t,x)=(at,x)$, and continue by
the standard strand outside that interval. As $a$ decreases from $1$
to a fixed $a_0>0$, this gives a homotopy into the fixed-collar model.
It preserves that subspace throughout and commutes with deletion of
strands. We use the all-orders convention for both the cores and the
end disks of parametrized tubes.

\subsection{The exterior model}
Put $X_L=\overline{B^3\setminus\nu L}$. The punctured sphere left on the
boundary of the ball and the lateral annuli of the $m$ tubes form a
connected closed surface of genus $m$. In the complementary ball in $S^3$,
attaching the same tubes gives a handlebody of genus $m$.

\begin{prop}\label{prop:model}
There are homotopy equivalences
\[
  \E_L \simeq B\D(X_L) \simeq K\bigl(\mc(X_L\rel\partial X_L),1\bigr).
\]
The component has the homotopy type of a finite CW complex. In the
one-strand case $\K_J\simeq B\D(E(J))$.
\end{prop}

\begin{proof}
We recall the orbit construction of \cite[Section~5.1 and
Lemma~6.7]{BK}, since we will use the orbit map itself. Thicken the
intervals to parametrized tubes with prescribed ends. The space of such
thickenings of a fixed core has the homotopy type of its space of normal
framings, by tubular neighborhood uniqueness. On each strand this is
$\Omega\SO(2)$ after choosing a reference framing. Close the strand and
a pushoff by fixed framed arcs outside the ball. Their linking number
changes by one under a full twist and is invariant in a family of thick
links. The zero choice therefore picks out a contractible component of
each framing fiber, without monodromy on the choices. Forgetting the
thickening on this component is a homotopy equivalence.

Let $G=\D(B^3)$ act on the thick links. The orbit map is a locally
trivial fibration, as in \cite[Proposition~4.8]{BD}. The same proof
works for a finite union of tubes. To see the jet condition in local
isotopy extension, write a nearby tube embedding in exponential
coordinates along the given one, using a product metric at the ends.
The displacement is flat on the end disks. Extend this vector field
across the lateral faces in product charts, with a cutoff. Near a rim
use a smooth extension in the lateral variable only, which preserves
flatness in the end variable. A partition of unity gives a continuous
local extension flat on $\partial B^3$. Exponentiating small extensions
gives local sections. For cores the same construction extends fields
constantly in the normal directions before applying a cutoff.

The group $G$ is weakly contractible by collar comparison and Hatcher's
proof of the Smale conjecture \cite[Appendix]{Smale}. Its stabilizer
fixes the parametrized tubes pointwise. Restriction and extension by
the identity identify the stabilizer up to weak equivalence with
$\D(X_L)$, using product coordinates before rounding the corners.
This proves the first equivalence. As usual one can take CW models for
these classifying spaces. The smooth embedding spaces and the spaces
with fixed collars have CW type, by their local charts as open sets of
spaces of smooth maps in the ball model.

A compact connected codimension-zero submanifold of $S^3$ with connected
nonempty boundary has connected exterior. Indeed, each exterior component
meets the boundary, and the exterior collar is connected. A sphere in the
interior of the submanifold has this exterior on one side, so the ball
on the other side lies in the submanifold by smooth Schoenflies
\cite[Chapter~1]{Hatcher3}. In particular $X_L$ is irreducible.
The Main Theorem of \cite{HM}, with the full boundary fixed, now gives
the second equivalence and finiteness. Closing one interval by a trivial
arc adds only a collar to its exterior, giving the last assertion.
\end{proof}

We will use the following more general consequence of the same theorem.
If $V$ is compact, connected, orientable and irreducible, and $R$ is a
nonempty union of boundary components including every compressible one,
then
\begin{equation}\label{eq:HM}
              \pi_q\Diff(V\rel R)=0\qquad(q\geq1).
\end{equation}
In particular, to prove \eqref{eq:support} it suffices to compute the
map on components. This avoids any assumption about higher homotopy
groups of spaces of systems of cutting surfaces.

\section{Disks and annuli}\label{sec:annuli}

Throughout this section $X$ satisfies the hypotheses of
Theorem~\ref{thm:support}. Its embedding in $S^3$ will be used both
to control the boundary after cutting and to identify the pieces
responsible for the relative mapping classes.

\begin{lem}\label{lem:connect}
After any sequence of cuts along disjoint proper disks and annuli, every
connected component has connected boundary and is irreducible.
\end{lem}
\begin{proof}
Alexander duality gives $H_2(X;\Z)=0$ since the exterior is connected.
Reverse one cut by adjoining a product neighborhood of the cutting
surface. The intersection with the cut manifold is a pair of copies of
a disk or annulus, with zero second homology. Mayer--Vietoris therefore
injects the direct sum of the second homology groups of the cut pieces
into the preceding second homology group. This also covers a
nonseparating cut.

For a connected piece $Y$ with $b$ boundary components, the boundary
of its relative fundamental class generates the diagonal in
$H_2(\partial Y;\Z)=\Z^b$, using boundary orientations. Since
$H_2(Y;\Z)=0$, this diagonal is the whole group. Thus $b=1$.
Realize the cuts by deleting small open product neighborhoods in $S^3$.
The sphere argument of Proposition~\ref{prop:model} proves irreducibility.
\end{proof}

\begin{lem}\label{lem:disks}
Let $D$ be a complete system of compressing disks, so that all components
$M$ of $X\cut D$ have incompressible boundary. Gluing induces an
isomorphism
\[
          \prod_M\mc(M\rel\partial M)\xrightarrow{\ \cong\ }
                         \mc(X\rel\partial X).
\]
\end{lem}
\begin{proof}
As in \cite[Section~4, p.~106]{HM}, the space of parametrized embeddings
of $D$ with the given boundary has trivial $\pi_0$ and $\pi_1$.
Restriction to $D$ therefore identifies the relative mapping class group
with the group obtained by also fixing $D$ pointwise. The fixed outer
boundary distinguishes the two sides of each disk and every cut piece
meets an open part of that boundary. Cutting and gluing give the stated
map. A system as above exists by successive compression and the loop
theorem.
\end{proof}

\subsection{The undoubled characteristic system}
Fix one $M$ whose boundary $S_0$ has genus at least two. We use the
torus--annulus decomposition in the precise form of
\cite[Section~4, pp.~106--107]{HM}. Choose an inclusion-minimal system
$\T\cup\A$ of incompressible tori and proper incompressible annuli.
We use it \emph{before} the doubling of the cutting surfaces in that
reference. For each cut piece $W$ use subscripts to denote its faces.
The three possibilities are as follows.
\begin{enumerate}
\item In a simple piece the torus components $T_W$ of the boundary
and the annular frontier $A_W$ are the cusp faces. The remaining
surface $B_W=\overline{\partial W\setminus(T_W\cup A_W)}$ is on $S_0$.
Each of its components has negative Euler characteristic. Simplicity
includes the conditions on maps of tori and annuli in \cite[Section~3]{HM}.
\item In an interval bundle over a surface of negative Euler
characteristic, $B_W=W\cap S_0$ is the entire horizontal boundary and
$A_W$ is the vertical boundary.
\item In a Seifert fibered piece, $W\cap S_0$ is a union of fibers.
\end{enumerate}
Here and below an intersection with the old boundary is understood on
the cut-open manifold. In the first two cases, whenever $B_W$ is
nonempty, we have
\begin{equation}\label{eq:side}
                     \mc(W,A_W\rel B_W)=1.
\end{equation}
For the simple case, Proposition~3.2 of \cite{HM} identifies the group
with $H_1(R_0;\Z)$, where $R_0$ consists of the Euler characteristic
zero components of the fixed surface. There are none for $R=B_W$.
For the interval bundle use Lemma~2.1 of \cite{HM} with the horizontal
boundary fixed.

\begin{lem}[Detection of annular twists]\label{lem:twists}
For $f\in\Diff(M,\T\cup\A\rel S_0)$ and every $A\in\A$, the restriction
$f|_A$ represents zero in $\pi_0\Diff(A\rel\partial A)\cong\Z$.
\end{lem}
\begin{proof}
The fixed boundary circles distinguish each annulus. Near a boundary
circle the two sides of the annulus are distinguished by the two sides
of the circle in $S_0$. Hence $f$ preserves both incident faces, even
if the faces belong to the same cut piece.

We claim that at least one incident piece is simple or an interval
bundle. Suppose both faces belonged to Seifert pieces. Each face is
vertical. Indeed, its boundary circles are fibers and the intervening
annulus on the boundary torus is saturated. Choose fiber coordinates
$S^1\times[0,1]$ on both faces. A gluing carrying the boundary circles
to their prescribed partners can be made fiber preserving by isotopy
relative to these circles. To see this, first interpolate the prescribed
circle diffeomorphisms by a path in the appropriate component of
$\Diff(S^1)$, reversing the interval parameter if necessary. The
difference from the desired gluing is a relative mapping class of the
annulus. Each such class has a fiber-preserving representative
\[
                       (z,t)\longmapsto(e^{2\pi\mathrm{i}kt}z,t),
                       \qquad k\in\Z .
\]
One can make the rotation constant near the ends by reparametrizing $t$.

Consequently the Seifert structures join, with the remaining old boundary
still saturated. In the self-gluing case this identifies two disjoint
boundary intervals of the base orbifold. Rounding their endpoints again
gives a Seifert fibration, possibly with fiber orientation reversed around
a loop. Deleting $A$ would thus preserve the permitted piece types and
face conditions, contrary to minimality.

Choose the simple or interval-bundle side $W$. It meets $S_0$ along an
open face and is preserved by $f$. By \eqref{eq:side} the restriction
$f|_W$ is isotopic to the identity through maps preserving the annular
frontier and fixing $B_W$. Restrict this isotopy to the chosen copy of
$A$. Both boundary circles stay fixed pointwise, as required.
\end{proof}

\subsection{Cutting without losing the torus marking}
For $Y$ a component of $M\cut\A$, put $\T_Y=\T\cap Y$. We retain these
tori from $M$ because cutting along the annuli changes the boundary
pattern.

\begin{prop}\label{prop:annuli}
Gluing and forgetting, respectively, induce isomorphisms
\begin{align}
 \prod_Y\mc(Y\rel\partial Y)&\xrightarrow{\ \cong\ }\mc(M\rel S_0),
                                              \label{eq:glueann}\\
 \mc(Y,\T_Y\rel\partial Y)&\xrightarrow{\ \cong\ }\mc(Y\rel\partial Y)
                                         \quad\text{for each }Y.
                                              \label{eq:keeptori}
\end{align}
\end{prop}
\begin{proof}
Consider the forgetful maps
\[
 \mc(M,\T\cup\A\rel S_0)\longrightarrow
 \mc(M,\A\rel S_0)\longrightarrow\mc(M\rel S_0).
\]
Their composite is an isomorphism by relative uniqueness and the
isotopy statement in \cite[Section~4, p.~107]{HM}. The second arrow
is injective by \cite[Lemma~1.3(i)]{HM}. Indeed, an isotopy from the
identity to a map preserving $\A$ can be deformed, with endpoints and
$S_0$ fixed, to one preserving $\A$ at all times. Both arrows are
therefore isomorphisms.

In either stabilizer restrict to the parametrized annuli. By
Lemma~\ref{lem:twists} and the first isomorphism the image lies in
\[
                         \prod_{A\in\A}\Diff_0(A\rel\partial A).
\]
Each factor is contractible by the surface diffeomorphism theorem
\cite{Gramain}. Restriction is a fibration onto this product. Concretely,
in a product neighborhood $A\times[-\epsilon,\epsilon]$ extend a
time-dependent vector field on $A$ by multiplying by a bump function
of the normal coordinate equal to one at zero. The field vanishes on
$\partial A$, so its extension vanishes on $S_0$. These neighborhoods
are disjoint from one another and from $\T$. This construction also
lifts families of isotopies.

It follows in both stabilizers that pointwise fixation of all annuli
induces an isomorphism on components. Each cut piece meets an open part
of $S_0$ and the two sides of each annulus are preserved. After collar
straightening the two fiber groups on components are the products of
the relative groups of $Y$, respectively with and without $\T_Y$.
This proves \eqref{eq:glueann}. The map between the two products is
the product of the individual forgetful maps. Since it is an isomorphism,
so is each of those maps, proving \eqref{eq:keeptori}.
\end{proof}

\section{The piece meeting the boundary}\label{sec:procedure}

Let $Y$ be an annulus-cut piece with $S=\partial Y$ of genus at least
two. Each retained torus is incompressible in $Y$ since it was
incompressible in $M$. It separates $Y$ because it separates $S^3$.
The dual graph of $\T_Y$ is therefore a tree. By
Lemma~\ref{lem:connect}, exactly one vertex $W$ meets $S$. We call it
the root. Write $F_1,\ldots,F_r$ for its frontier tori and $Q_j$ for
the closure of the side of $F_j$ away from $S$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick,
 piece/.style={circle,draw=ink,fill=white,minimum size=5.4mm,inner sep=0pt},
 region/.style={rounded corners=6pt,draw=water!68,fill=water!6,line width=.55pt},
 every node/.style={font=\small}]
 \node[piece,minimum size=10mm,fill=ink!8] (w) at (0,0) {$W$};
 \node[piece] (u) at (2.35,.87) {};
 \node[piece] (v) at (3.45,1.32) {};
 \node[piece] (x) at (3.45,.42) {};
 \node[piece] (z) at (4.53,.42) {};
 \node[piece] (a) at (2.35,-.94) {};
 \node[piece] (b) at (3.45,-.94) {};
 \node[piece] (c) at (-2.45,0) {};
 \begin{scope}[on background layer]
 \node[region,fit=(u)(v)(x)(z),inner sep=6pt] (one) {};
 \node[region,fit=(a)(b),inner sep=6pt] (two) {};
 \node[region,fit=(c),inner sep=6pt] (three) {};
 \draw[ink] (w)--(u) (w)--(a) (w)--(c) (u)--(v) (u)--(x)--(z) (a)--(b);
 \end{scope}
 \node[above=1pt,text=water] at (one.north) {$Q_1$};
 \node[right=3pt,text=water] at (two.east) {$Q_2$};
 \node[above=1pt,text=water] at (three.north) {$Q_3$};
 \node[above=1pt] at (1.07,.42) {$F_1$};
 \node[below=1pt] at (1.07,-.43) {$F_2$};
 \node[above=1pt] at (-1.22,0) {$F_3$};
 \node[above=2pt,text=ink] at (w.north) {$S\subset\partial W$};
\end{tikzpicture}
\caption{Dual tree of $\T_Y$. Vertices represent pieces and edges represent
tori. The pieces in each box glue to one knot exterior $Q_j$, with
$W\cap Q_j=\partial Q_j=F_j$. Internal edges give no additional factors
in Theorem~\ref{thm:links}.}\label{fig:root}
\end{figure}

\begin{lem}\label{lem:root}
Leaving the frontier tori free, we have
\[
               \pi_0\Diff(W\rel S)=1,\qquad \pi_1\Diff(W\rel S)=0.
\]
\end{lem}
\begin{proof}
The root is an original piece of the undoubled system, with the cut
annular faces now part of the fixed surface. A Seifert fibered piece
cannot have $S$ as a boundary component. Thus $W$ is simple or an
interval bundle, and $S=B_W\cup A_W$ with $B_W\ne\varnothing$.
Every $f\in\Diff(W\rel S)$ lies in $\Diff(W,A_W\rel B_W)$. By
\eqref{eq:side} it is isotopic there to the identity. In particular
this isotopy preserves $S$ setwise.

Restrict to the \emph{whole closed surface} $S$. The fibration
\[
       \Diff(W\rel S)\longrightarrow\Diff(W,S)
                     \longrightarrow\Diff(S)
\]
over the extendible components is injective on $\pi_0$ at the first
arrow, since $\pi_1\Diff_0(S)=0$ for $g(S)\geq2$ \cite{Gramain}.
The preceding isotopy gives the first assertion. This argument avoids
extending arbitrary boundary jets across the seams of $A_W$ and $B_W$.

The manifold $W$ is irreducible by cutting along incompressible tori,
and every boundary component other than $S$ is incompressible in $W$.
Equation~\eqref{eq:HM} with $R=S$ gives the second assertion.
\end{proof}

\begin{prop}[Extension across the root]\label{prop:root}
The $Q_j$ are exteriors of nontrivial knots, and gluing is an isomorphism
\begin{equation}\label{eq:root}
        \prod_{j=1}^r\mc(Q_j\rel F_j)
                      \xrightarrow{\ \cong\ }\mc(Y\rel S).
\end{equation}
\end{prop}
\begin{proof}
Put $F=\bigcup_j F_j$. By \eqref{eq:keeptori} every relative mapping class
has a representative preserving $\T_Y$, hence preserving $W$ and $F$.
Thus $\mc(Y,F\rel S)\to\mc(Y\rel S)$ is onto. It is injective by
\cite[Lemma~1.3(ii)]{HM} applied to $F$. Indeed $Y$ has nonempty
boundary and cannot fiber over a circle with closed fiber $F$. For
$F=\varnothing$ the conclusion is immediate.

Every element of $\Diff(Y,F\rel S)$ preserves the component on the
$S$ side of the cut. Restriction to that component gives a fibration
\[
 \mathcal N \longrightarrow \Diff(Y,F\rel S)
                  \xrightarrow{\ \rho\ } \Diff(W\rel S),
\]
where $\mathcal N$ fixes $W$ pointwise. The image contains the identity
component by isotopy extension, so $\rho$ is onto by
Lemma~\ref{lem:root}. The relevant exact sequence is
\[
 \pi_1\Diff(W\rel S)\longrightarrow \pi_0\mathcal N
 \longrightarrow \mc(Y,F\rel S)\longrightarrow \pi_0\Diff(W\rel S).
\]
The right-hand vanishing allows every representative to be made
stationary on $W$. The left-hand vanishing ensures that no loop on
$W$ kills a relative class on the other side. As $\mathcal N$ restricts
to independent maps with identity jets on the $Q_j$, this proves
\eqref{eq:root}.

Finally the connected exterior of $Y$ in $S^3$ lies on the $S$ side
of each $F_j$. Thus $Q_j$ is the entire closed side of $F_j$ opposite
$S$ in $S^3$. At least one side of $F_j$ in $S^3$ is a solid torus by Alexander's
torus theorem \cite[Chapter~1]{Hatcher3}. Indeed, if both sides were
incompressible, van Kampen's theorem would embed $\Z^2$ in
$\pi_1(S^3)$. A compressing disk on one side cuts that side to a ball
by Schoenflies, and reversing the cut adds one handle. It cannot be $Q_j$, since a meridian
disk would compress $F_j$ in $Y$. The core of the other solid torus
is the required knot. Its exterior has incompressible boundary, so the
knot is nontrivial.
\end{proof}

\subsection{Extracting the list of knots}
The following prescription includes all low-genus cases. If the boundary
of a piece is a sphere or a torus, apply step~\textup{(iii)} directly.
\begin{enumerate}
\item Cut $X$ along a complete compressing disk system. In each resulting
piece with boundary of genus at least two choose a minimal undoubled
torus--annulus system as in Section~\ref{sec:annuli}.
\item Cut along the annuli. For each resulting piece of boundary genus
at least two, record the knot for each \emph{entire} region $Q_j$ of
Proposition~\ref{prop:root}. Stop at the first torus in each direction
from the root, as in Figure~\ref{fig:root}.
\item A piece with sphere boundary is a ball. Discard it, and also discard
solid tori. For any other piece with torus boundary, record the core
of its complementary solid torus in $S^3$.
\end{enumerate}

\begin{proof}[Proof of Theorems~\ref{thm:support} and~\ref{thm:links}]
The sphere and torus alternatives follow from Schoenflies and Alexander's
torus theorem. A ball has trivial relative mapping class group, and so
does a solid torus by cutting along a meridian disk. For all other
pieces compose the gluing maps of Lemma~\ref{lem:disks} and
Propositions~\ref{prop:annuli} and~\ref{prop:root}. They give an
isomorphism on components induced by extension from the recorded
regions.

When a recorded region has a face on a cut or on $\partial X$, push its
boundary slightly inward along a collar. The resulting copies are
disjoint in $\Int X$. Extension from such a smaller copy induces the
same isomorphism on components. Indeed, conjugate a representative
stationary on a collar by a family of collar shrinkings and extend by
the identity along the way. This gives an isotopy from the original
extension to the new one. Equation~\eqref{eq:HM} on source and target
now proves \eqref{eq:support}.

Apply this result to $X_L$ and pass to classifying spaces.
Proposition~\ref{prop:model} identifies the resulting equivalence with
\eqref{eq:product}, up to the choices of models. This proves both
theorems. The prescription computes a homotopy type for any allowed
choices. It does not require a uniqueness assertion for factorizations
of spaces into products.
\end{proof}

\subsection{Tori outside the chosen system}
Part of the argument works for arbitrary incompressible tori. It gives
a way of detecting subgroups without finding the characteristic system.

\begin{prop}\label{prop:arbitrary}
Let $X$ be as in Theorem~\ref{thm:support}, with $S=\partial X$.
Suppose $F_1,\ldots,F_r$ are disjoint incompressible tori in $\Int X$
such that the closed sides $Q_j$ away from $S$ are pairwise disjoint.
Extension by the identity induces an injection
\[
               \prod_j\mc(Q_j\rel F_j)\lhook\joinrel\longrightarrow
                                         \mc(X\rel S).
\]
\end{prop}
\begin{proof}
Put $F=\bigcup_j F_j$ and $W=X\setminus\bigcup_j\Int Q_j$.
The component on the $S$ side is $W$, since the $Q_j$ are disjoint.
It is irreducible, and the $F_j$ are incompressible in it.
Hence $\pi_1\Diff(W\rel S)=0$ by \eqref{eq:HM}. Apply the restriction
sequence in the proof of Proposition~\ref{prop:root}, now to
$\Diff(X,F\rel S)$ over the extendible components of $\Diff(W\rel S)$.
The vanishing gives injectivity into $\mc(X,F\rel S)$. Forgetting
$F$ is injective by \cite[Lemma~1.3(ii)]{HM}. Neither step requires
that every mapping class of $X$ preserve $F$ up to isotopy.
\end{proof}

\section{Realization by changing one strand}\label{sec:real}

We prove Theorem~\ref{thm:realization}. The construction separates two
tasks. We place the desired knot exteriors in balls disjoint from the
given link, then change one strand so that an isotopy of the resulting
exterior must respect those regions.

\subsection{An excellent complement}
We use the full conclusion of Myers' theorem \cite[Theorem~1.1,
pp.~116--117]{Myers}. In particular, if a compact connected orientable
three-manifold has no sphere boundary component, any properly embedded
arc is homotopic relative to its ends to infinitely many arcs with
pairwise nonhomeomorphic excellent exteriors. Each new arc can be taken
ribbon concordant to the given one, with the new arc at the top. In our
setting excellence implies irreducibility, boundary incompressibility,
atoroidality and acylindricity.

Omit unknot factors in $P$. Take pairwise disjoint closed balls
$B_1,\ldots,B_s$ in $\Int B^3$ disjoint from $C$. In $\Int B_j$ embed
a copy $Q_j$ of $E(J_j)$. Such an embedding is obtained by removing
from $S^3$ a small open ball with closure inside $\Int\nu J_j$ and
identifying the remaining ball with $B_j$. Choose the tubes about $U$
disjoint from the balls and the moving strand. Set
\[
       V=\overline{B^3\setminus\nu U},\qquad
       N=V\setminus\bigcup_{j=1}^{s}\Int Q_j,\qquad
       F_j=\partial Q_j .
\]
The complement of $Q_j$ in $B_j$ is a solid torus with an open ball
removed. Thus $N$ is connected. Its boundary consists of the genus
$m-1$ surface $\partial V$ and the $s$ tori $F_j$. This is where
$m\geq2$ matters. The manifold $N$ has no sphere boundary component, even when
$m=2$ and every component of $\partial N$ is a torus.

Apply Myers' theorem to the \emph{single} arc $C_i$ in $N$. Write $a_n$
for the resulting arcs and put
\[
 W_n=\overline{N\setminus\nu a_n},\qquad
 L_n=U\cup a_n,\qquad
 X_n=X_{L_n}= W_n\cup_{\bigsqcup F_j}\bigsqcup_{j=1}^{s}Q_j .
\]
Straightening at the ends gives the prescribed long-link collars. The
arc homotopy takes place in the complement of $U$, so it gives a
link homotopy after adjoining the stationary strands. The concordance
in $N\times[0,1]$ is disjoint from $U\times[0,1]$. Adjoining the latter
gives the asserted ribbon concordance. The boundary of $W_n$ consists
of the genus $m$ surface $S_n=\partial X_n$ together with the $F_j$.

\begin{lem}\label{lem:excellent}
The tori $F_j$ are precisely the frontier tori of the piece meeting
$S_n$ in the minimal torus decomposition of $X_n$. This piece is $W_n$.
Extension induces a weak equivalence
\[
                  \prod_j\D(Q_j)\weak \D(X_n).
\]
\end{lem}
\begin{proof}
We first check simplicity in the sense used in Section~\ref{sec:annuli}.
The interior cusp ends of $W_n$ correspond to the $F_j$. More precisely,
by hyperbolization for excellent manifolds, $W_n\setminus\bigcup_j F_j$
has a complete finite-volume hyperbolic metric with totally geodesic
boundary $S_n$ \cite{KS}. The cusp subgroups account for
every rank-two free abelian subgroup. Consider a $\pi_1$-injective
annulus map with both boundary circles on $S_n$. Lift its universal
strip to the convex universal cover. The element represented by the
core stabilizes the boundary planes containing the two lifted edges.
It is loxodromic since the boundary surface is closed and hyperbolic.
Its axis would lie in both planes. Distinct boundary planes are disjoint,
so the planes coincide. Equivariant projection to that plane homotopes
the annulus into $S_n$ relative to its boundary. This verifies the
condition on annulus \emph{maps} in \cite[Section~3]{HM}. The boundary
is incompressible and the genus of $S_n$ rules out a torus product.

The $Q_j$ are nontrivial knot exteriors and have incompressible boundary.
Gluing along the $F_j$ preserves irreducibility and the incompressibility
of the gluing tori and of $S_n$. For incompressibility one can also use
the normal form theorem for the resulting amalgamated products.
Adjoin the minimal JSJ systems inside the $Q_j$ to the $F_j$. This is
a torus--annulus system of the required types, with no annuli.

For clarity, no $F_j$ can disappear on passing to a minimal subsystem.
If it did, the enlarged piece meeting $S_n$ would contain $F_j$ as an
incompressible torus. It could not be parallel to a boundary torus.
The side toward $S_n$ has a higher-genus boundary, and the side inside
$Q_j$ cannot be a torus product. It is either all of $Q_j$ or reaches
a retained torus essential in $Q_j$. In the latter case a product would
make that torus parallel to $\partial Q_j$ in $Q_j$. The enlarged
piece is thus not simple. Its boundary excludes a Seifert fibration.
An interval bundle with boundary over a surface of negative Euler
characteristic cannot contain this $\Z^2$ in its fundamental group.
This contradicts the required piece types. Minimality inside each
$Q_j$ finishes the check.

By uniqueness of the minimal system \cite[Section~4]{HM}, the piece
incident to $S_n$ is intrinsically determined up to isotopy.
Proposition~\ref{prop:root} and \eqref{eq:HM} give the weak equivalence.
When $s=0$, $W_n=X_n$ is itself simple and the same argument has empty
frontier.
\end{proof}

A homeomorphism between two of the $X_n$ would carry the piece meeting
the unique boundary component to its counterpart up to isotopy.
It would give a homeomorphism between the corresponding $W_n$, contrary
to Myers' theorem. This proves the required distinction even for
unmarked exteriors. Lemma~\ref{lem:excellent} and
Proposition~\ref{prop:model} give $\E_{L_n}\simeq P$.

\subsection{A family supported in balls}
Fix one of the resulting links $L=L_n$. It is important that the
balls were chosen to miss $U$. They need not miss the new strand.
The next proposition realizes the product equivalence inside a single
fiber of the deletion map.

\begin{prop}\label{prop:local}
There is a space $Z\simeq P$ and a homotopy equivalence
$\Phi\colon Z\to\E_L$ such that every link in its image agrees with
$L$ off $\bigcup_j B_j$ and on $U$.
\end{prop}
\begin{proof}
Use the same ambient group $G=\D(B^3)$ as in Proposition~\ref{prop:model}
and take a zero-framed thickening of $L$ disjoint
from the $Q_j$ and with the tubes on $U$ disjoint from the $B_j$.
Write $H\subset G$ for its pointwise stabilizer and put
\[
        G_0=\prod_j\D(B_j),\qquad H_0=\prod_j\D(Q_j).
\]
All maps in the diagram below are extensions by the identity.
\[
 \begin{tikzpicture}[baseline=(current bounding box.center),x=2.15cm,y=.88cm]
  \node (a) at (0,1) {$H_0$};
  \node (b) at (1,1) {$G_0$};
  \node (c) at (0,0) {$H$};
  \node (d) at (1,0) {$G$};
  \draw[->] (a)--(b); \draw[->] (c)--(d);
  \draw[->] (a)--node[left] {$\scriptstyle\simeq_w$}(c);
  \draw[->] (b)--node[right] {$\scriptstyle\simeq_w$}(d);
 \end{tikzpicture}
\]
The left arrow is a weak equivalence by Lemma~\ref{lem:excellent}
and the stabilizer description in Proposition~\ref{prop:model}. Both
groups on the right are weakly contractible by the ball theorem.

Take the homotopy quotients for right multiplication. The resulting
map
\[
          Z=G_0\mathbin{/\mkern-6mu/}H_0
              \longrightarrow G\mathbin{/\mkern-6mu/}H
              \longrightarrow G/H
\]
is a weak equivalence. Indeed, compare the fibrations over $BH_0$
and $BH$ with fibers $G_0$ and $G$. For the last arrow use the
principal $H$-bundle given by the thick-link orbit map. The composite
to the core space sends a representative with group coordinate $g$
to $gL$. It factors through this orbit of $G_0$ since $H_0$ fixes
the thickening. There is no need to identify $H_0$ with the full
stabilizer in $G_0$. The support condition follows at once. Replacing
the source by a CW approximation if necessary gives the claimed
homotopy equivalence, with $Z\simeq BH_0\simeq P$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:realization}]
The composite $p_i\Phi$ is constant, so $p_i$ is nullhomotopic.
Isotopy extension makes deletion a fibration. Restricting to the source
component retains the lifting property and maps onto $\E_U$ by path
lifting. Its strict fiber $F$ over $U$ is the space of embeddings of
the remaining interval in the complement of $U$ that give links in
$\E_L$. Its components have CW type by the same embedding charts as
above. The exact sequence of the fibration gives a transitive action
of $\pi_1(\E_U,U)$ on $\pi_0 F$ with stabilizer $\im(p_i)_*=1$ at $L$.
For each component $F'$ it also gives an isomorphism
$\pi_1 F'\to\pi_1\E_L$, since $\pi_2\E_U=0$, and all higher groups of
$F'$ vanish. Whitehead's theorem proves the claim. Equivalently,
noncanonically,
\[
                  F\simeq \coprod_{\pi_1(\E_U,U)} P .
\]
This formula concerns the fiber in the specified link component.
\end{proof}

\section{Reading the factors}\label{sec:read}

\subsection{The one-strand recursion}
Here are the rules needed to turn \eqref{eq:product} into a description
in standard spaces. We state them to specify exactly where permutation
actions enter. These are Budney's results \cite[Theorems~1.1, 2.3,
2.4 and 3.8, and Section~4]{Budney}. Write $G_J=\pi_1\K_J$.

The unknot contributes a point, a nontrivial torus knot contributes
$S^1$, and a hyperbolic knot contributes $S^1\times S^1$. A nontrivial
cabling of a companion $K$ contributes $S^1\times\K_K$.

For $J=K_1\mathbin{\#}\cdots\mathbin{\#}K_d$ a sum of $d\geq2$ prime
knots, let $\Sigma_J\leq\Sigma_d$ permute summands of the same long-knot
type. Let $B_{\Sigma_J}$ be its inverse image under the natural map from
the braid group $B_d$ to $\Sigma_d$. With ordered configurations in
the plane one has
\begin{equation}\label{eq:sum}
 \K_J\simeq
 \left(\Conf_d(\R^2)\times\prod_{\ell=1}^d\K_{K_\ell}\right)
 \big/\Sigma_J,\qquad
 G_J\cong\left(\prod_{\ell=1}^d G_{K_\ell}\right)\rtimes B_{\Sigma_J}.
\end{equation}
The action on the space is diagonal. The group description follows by
projecting to $\Conf_d(\R^2)/\Sigma_J$ and choosing equal basepoints for
equal factors to obtain a section. The braid action factors through
$\Sigma_J$.

For a hyperbolic splice, write $(P_0,\ldots,P_d)$ for the knot-generating
link with distinguished component $P_0$ and children $K_\ell$. Consider
the isometries of its hyperbolic exterior extending to orientation-preserving
diffeomorphisms of the link pair preserving $P_0$ and its orientation.
Let $A_J$ be the subgroup whose signed permutation action preserves the
product of the specified child components. A negative sign uses long-knot
inversion. The group $A_J$ is cyclic and acts faithfully on $\SO(2)$
by translations. In this case
\[
 \K_J\simeq S^1\times
 \left(\SO(2)\times\prod_{\ell=1}^d\K_{K_\ell}\right)\big/A_J,\qquad
 G_J\cong\Z\times
 \left(\left(\prod_{\ell=1}^dG_{K_\ell}\right)\rtimes_\varphi\Z\right).
\]
Here the quotient acts on the parenthesized product only. The monodromy
$\varphi$ comes from lifting a circuit of $\SO(2)/A_J$ and choosing
a path back to the basepoint in the fiber. A different path changes
the automorphism by an inner automorphism. The extension splits because
the base circle has infinite cyclic fundamental group. Each recursion
passes to shorter companionship trees.

\begin{ex}[Two copies of one knot]\label{ex:copies}
Let $T$ be a trefoil. Two copies recorded on different branches at the
root give $\K_T\times\K_T\simeq S^1\times S^1$. A single recorded
exterior $E(T\mathbin{\#}T)$ gives a different answer. In
\eqref{eq:sum}, $B_{\Sigma_J}=B_2\cong\Z$ and its generator exchanges
the two copies of $\Z$. The resulting group
$\Z^2\rtimes\Z$ is nonabelian. The difference can be detected while
keeping the second strand of the trivial two-string link fixed.
Theorem~\ref{thm:realization} realizes both choices in that way, with
the same initial link.
\end{ex}

\begin{cor}[A sharp lower bound]\label{cor:tori}
If $X_L$ contains $r$ incompressible tori as in
Proposition~\ref{prop:arbitrary}, then $\pi_1\E_L$ contains $\Z^r$.
In particular its integral cohomological dimension is at least $r$.
For every $r\geq0$, every initial link $C$ with $m\geq2$ and every
choice of $i$, equality holds for infinitely many realizations in
Theorem~\ref{thm:realization}.
\end{cor}
\begin{proof}
Each $Q_j$ is a nontrivial knot exterior by the last paragraph of
the proof of Proposition~\ref{prop:root}. Each corresponding group
contains an infinite cyclic subgroup by the one-strand formulas.
Apply Proposition~\ref{prop:arbitrary} and monotonicity of cohomological
dimension under passage to subgroups. For equality take $r$ trefoils
as separate factors in Theorem~\ref{thm:realization}. The gluing tori
satisfy the hypotheses, and $\E_L$ is homotopy equivalent to the $r$-torus.
\end{proof}

For $m\geq2$ this recovers the contractibility criterion for long links
from \cite[Corollary~2.4]{CK} and Proposition~\ref{prop:model}.
Indeed, an incompressible torus gives a nontrivial group by the corollary.
Conversely, the frontier of every recorded knot exterior, pushed slightly
inside if necessary, is incompressible in $X_L$. It is incompressible
in its annulus-cut piece, and gluing back along incompressible annuli
and disks injects each vertex group by the normal form theorem.
Thus an atoroidal exterior gives the empty product.

\begin{ex}[A disconnected fiber]
Start with a split pair consisting of a trefoil and a straight strand.
Keep the trefoil fixed and apply Theorem~\ref{thm:realization} with
the empty product. The new link component is contractible, whereas
deletion maps it onto a space homotopy equivalent to $S^1$. The fiber
has a $\Z$-family of contractible components. In particular, requiring
the trefoil to stay fixed during an isotopy distinguishes infinitely
many classes of the other strand inside a single long-link component.
\end{ex}

\subsection{A based group description}
The relative group also has a formulation using only the fundamental
group and its marked boundary image. The marking matters when the
boundary is compressible.

\begin{cor}\label{cor:based}
For $b\in\partial X_L$ put $G=\pi_1(X_L,b)$ and
$P=\im(\pi_1(\partial X_L,b)\to G)$. Then
\[
 \{\alpha\in\Aut(G)\mid \alpha|_P=\id_P\}
   \ \cong\ \mc(X_L\rel\partial X_L)
   \ \cong\ \pi_1(\E_L,L)
   \ \cong\ \prod_jG_{J_j}.
\]
\end{cor}
\begin{proof}
Write $X=X_L$ and $S=\partial X$. The manifold $X$ is irreducible,
with connected boundary of positive genus. Its first Betti number is
$m$, by Alexander duality for the complementary handlebody. In
particular $X$ is sufficiently large and aspherical
\cite[Section~1.1]{Waldhausen}. One can see sufficient largeness
directly by compressing an oriented proper surface representing a
nonzero class in $H_2(X,S;\Z)$ and discarding spheres and
boundary-parallel components. An essential disk is allowed.

For any connected based CW complex $Z$, the components of
$\Map_*(Z,X)$ correspond to homomorphisms $\pi_1Z\to G$, and each
component is weakly contractible. Indeed, after fixing the image of
one lift of the basepoint the corresponding equivariant maps of
universal covers extend over cells, also for families parametrized by
a disk relative to its boundary, since the target cover is contractible.
Apply this to the restriction fibration
\[
                  \Map_*(X,X)\longrightarrow\Map_*(S,X).
\]
The fiber over the inclusion consists of maps equal to the identity
on $S$. Since $S$ is connected, the fundamental group of the base
component is zero. Thus the components of the fiber correspond
bijectively to endomorphisms fixing $P$ pointwise. This argument uses
the image of the boundary homomorphism and does not require its
injectivity. Taking units gives homotopy equivalences relative to $S$.

For completeness, one can pass to the PL category with the boundary
fixed. By using a collar, push the image of the interior off the boundary
and make the map the identity on a smaller collar. Relative simplicial
approximation then gives a proper PL homotopy equivalence with the
prescribed boundary values. Hamilton's relative formulation of the
realization theorem \cite[Lemma~3]{Hamilton} gives a PL homeomorphism
in its relative homotopy class. Two such homeomorphisms which are
homotopic relative to the boundary are isotopic relative to it by
\cite[Theorem~7.1(a)]{Waldhausen}, applied to their difference.
The relative form of \cite[Theorem~2.2 and Section~3]{Hamilton}
allows a boundary-fixing homeomorphism straightened on a collar to be
represented by a PL one. The comparison of relative homeomorphism
and diffeomorphism groups follows from \cite[Section~3.4,
Corollary~1]{Cerf} and \cite{Smale}. This proves the first isomorphism.
The rest follows from Proposition~\ref{prop:model} and
Theorem~\ref{thm:links}.
\end{proof}

For the straight link the boundary group surjects onto the free
group $\pi_1 X$, and the relative automorphism group is trivial.
At the other extreme, for a hyperbolic knot the peripheral $\Z^2$
acts by inner automorphisms fixing itself pointwise. This action is
faithful since a hyperbolic knot group has trivial center. Passing to
outer automorphisms would lose these motions.

\end{document}